\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{008}
\newcommand{\PLversion}{1.0.5}
\DeclareMathSizes{10}{10}{8}{7}
\DeclareMathSizes{10.95}{10.95}{8}{7}
\ifdefined\XeTeXversion\else
  \IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\fi
\ifdefined\XeTeXversion
\newcommand{\PLpaint}[2]{#2}
\newcommand{\PLbox}[2]{\begingroup\setbox0=\hbox{\kern\fboxsep #2\kern\fboxsep}%
\rlap{\PLpaint{#1}{\vrule width\wd0 height\ht0 depth\dp0}}\box0\endgroup}

\else
\usepackage{xcolor}
\let\PLbox\colorbox
\let\PLpaint\textcolor
\definecolor{sea}{HTML}{185B61}
\definecolor{hot}{HTML}{AA3926}
\definecolor{ice}{HTML}{F1F4F5}
\fi
\hypersetup{pdftitle={Gap-Vertex Labellings of Generalized Petersen Graphs with Odd Inner Step},pdfauthor={Troy Valiyaparampil},
  pdfsubject={Period-two insertion and a nine-row pattern for gap-vertex labellings of generalized Petersen graphs with odd inner step.},
  pdfkeywords={generalized Petersen graphs, vertex-gap number, graph labelling, cyclic words, MSC 05C78, 05C15}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\gap}{\operatorname{gap}}
\newcommand{\vg}{\chi_v^g}
\title{Gap-Vertex Labellings of Generalized Petersen Graphs\\with Odd Inner Step}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{19 December 2026}
\newcommand{\datatitle}[2]{\par\smallskip\refstepcounter{table}\label{#1}%
  \noindent{\normalfont\small\textbf{Table~\thetable.} #2\par}\smallskip}
\newcommand{\figtitle}[2]{\par\smallskip\refstepcounter{figure}\label{#1}%
  \noindent{\normalfont\small\textbf{Figure~\thefigure.} #2\par}\medskip}
\newcommand{\PLat}[3]{\put(#1,#2){\makebox(0,0){#3}}}
\newcommand{\PLdot}[4]{\put(#1,#2){\PLpaint{#3}{\circle*{#4}}}}
\newcommand{\PLbar}[5]{\put(#1,#2){\PLpaint{#5}{\rule{#3pt}{#4pt}}}}
\begin{document}
\maketitle
\begin{abstract}
We prove that the generalized Petersen graph \(P(n,k)\) has
vertex-gap number \(3\) for odd \(k\ge3\) and odd \(n\ge9k\).
For \(k\in\{3,5,7\}\) the same value holds for every odd \(n>2k\).
A nine-row pattern gives labellings at \(n=9k\). The edge checks
reduce to the local checks of the pattern at \(k=7\).
Inserting two columns in a period-two prefix extends a labelling
to the next odd order with the same inner step. Both results are
formalized in Lean.
\end{abstract}
\PLsubjects{generalized Petersen graphs, vertex-gap number, graph labelling, cyclic words}{05C78, 05C15}

\section{Graph and gap conventions}

For \(1\le k<n/2\), the generalized Petersen graph \(P(n,k)\) has
vertices \(v_i,u_i\), indexed by \(i\in\Z/n\Z\), and edges
\(v_iv_{i+1}\), \(v_iu_i\), and \(u_iu_{i+k}\) \cite{watkins}.
A gap-\([q]\)-vertex labelling assigns labels in \(\{1,\dots,q\}\)
to vertices so that the largest minus the smallest label in each
vertex's neighbourhood gives a proper vertex colouring.
The vertex-gap number \(\vg(G)\) is the smallest such \(q\).
The vertex variant was introduced by Dehghan, Sadeghi and Ahadi
\cite{dehghan}. For generalized Petersen graphs, Sundarrajan and
Murugan give several exact families and conjecture a classification
\cite[Conjecture~4.1]{sm}. Their bipartite case gives
\(\vg(P(n,k))=2\) whenever \(n\) is even and \(k\) is odd
\cite[Theorem~3.1]{sm}.

\begin{theorem}\label{thm:range}
If \(k\ge3\) is odd and \(n\ge9k\) is odd, then \(\vg(P(n,k))=3\).
\end{theorem}

\begin{theorem}\label{thm:small}
If \(k\in\{3,5,7\}\) and \(n>2k\) is odd, then \(\vg(P(n,k))=3\).
\end{theorem}

For both theorems the lower bound is the chromatic lower bound
of Sundarrajan and Murugan \cite[Lemma~2.2]{sm}.
Here the outer vertices form an odd cycle, whereas a gap labelling
using at most two labels induces at most two gap colours.

\section{Local checks and insertion}

Write the labels as a cyclic word of columns \(w_i=(a_i,b_i)\),
where \(a_i\) labels \(v_i\) and \(b_i\) labels \(u_i\).
For three numbers let \(\gap(x,y,z)=\max(x,y,z)-\min(x,y,z)\).
The induced colours are
\[
 A_i=\gap(a_{i-1},a_{i+1},b_i),\qquad
 B_i=\gap(b_{i-k},b_{i+k},a_i).
\]
The three edge types give the comparisons
\begin{equation}\label{eq:checks}
 A_i\ne A_{i+1},\qquad A_i\ne B_i,\qquad B_i\ne B_{i+k}.
\end{equation}
With the window starting at \(i-k\), these comparisons read its
columns at offsets \(0,k-1,k,k+1,k+2,2k,3k\). Thus the three
tests at any \(i\) are determined by a forward window with offsets
\(0,\ldots,3k\).

For \(j\ge0\) let \(\alpha_j=(1+(j\bmod2),2)\), the columns of the
published labelling for the bipartite case \cite[Theorem~3.1]{sm}.
Suppose that a length-\(n\) word agrees with \(\alpha\) at indices
\(0,\ldots,W+1\), where \(n\ge W+2\). Insert \(\alpha_0,\alpha_1\)
at the beginning and shift the old word two positions to the right.
The enlarged word still agrees with \(\alpha\) through \(W+1\).

Every cyclic forward window with offsets \(0,\ldots,W\) in the
enlarged word occurs in the old word. For an enlarged start
\(i=0,1\), its window lies in the common prefix and agrees with the
old window at \(i\). For \(i\ge2\), compare with the old start \(i-2\).
Before wrapping, the two positions refer to the same old column.
If the enlarged position wraps, then the old position wraps at the
same offset. The wrapped indices coincide and are less than \(W\),
so both words have the same column there. This proves the window
claim. Taking \(W=3k\) preserves all comparisons
\eqref{eq:checks}. Repeating the insertion raises \(n\) by any
nonnegative even integer.

\section{A pattern of nine rows}

Write each column index as \(jk+r\), with \(0\le j<9\) and \(0\le r<k\).
The first four rows will supply the alternating prefix for insertion.
Table~\ref{tab:nine} uses five more rows to close the odd cycle.
\[
\begin{array}{c|ccccccccc}
j&0&1&2&3&4&5&6&7&8\\ \hline
r\ \mathrm{even}&(1,2)&(2,2)&(1,2)&(2,2)&(3,2)&(2,1)&(1,3)&(3,3)&(2,3)\\
r\ \mathrm{odd}&(2,2)&(1,2)&(2,2)&(1,2)&(3,3)&(1,3)&(3,3)&(2,3)&(1,2)
\end{array}
\]
\datatitle{tab:nine}{The label pair \((a_{jk+r},b_{jk+r})\) by row \(j\) and parity of \(r\).}
Since \(k\) is odd, \(jk+r\) has the parity of \(j+r\).
Consequently the first four rows agree with \(\alpha\), which
supplies the required prefix of length \(3k+2\).

At \(k=3\), Table~\ref{tab:nine} gives a word of length \(27\). At index zero
it gives \(A_0=0\), \(A_1=1\), \(B_0=2\), and \(B_3=0\), so all
three comparisons in~\eqref{eq:checks} hold there. For \(B_0\), the
subscript \(-3\) wraps to \(24\), giving
\(B_0=\gap(b_{24},b_3,a_0)=\gap(3,2,1)=2\).

To verify the labelling at arbitrary odd \(k\), start a window
at \(jk+r\). Replace its start by \(7j+c\) in the \(k=7\) pattern,
choosing \(c\) by Table~\ref{tab:map}. Seven columns suffice to
exhibit all three boundary positions and both interior parities.
\[
\begin{array}{c|ccccc}
r &0&k-2&k-1&\mathrm{other\ odd}&\mathrm{other\ even}\\ \hline
c&0&5&6&1&2
\end{array}
\]
\datatitle{tab:map}{Representatives of starting columns in a row of width seven.}
\par\smallskip\noindent
\begin{minipage}{\linewidth}\small
\begin{minipage}{.51\linewidth}
\centering\setlength{\unitlength}{1pt}
\begin{picture}(226,90)
\PLbar{25}{6}{88}{71}{ice}
\multiput(36,11)(22,0){9}{\multiput(0,0)(0,10){7}{\circle{2.3}}}
\PLat{11}{84}{\(r\backslash j\)}
\PLat{11}{71}{\(0\)}\PLat{11}{31}{\(4\)}\PLat{11}{21}{\(5\)}\PLat{11}{11}{\(6\)}
\PLat{36}{84}{\(0\)}\PLat{58}{84}{\(1\)}\PLat{80}{84}{\(2\)}\PLat{102}{84}{\(3\)}\PLat{124}{84}{\(4\)}\PLat{146}{84}{\(5\)}\PLat{168}{84}{\(6\)}\PLat{190}{84}{\(7\)}\PLat{212}{84}{\(8\)}
\PLbar{36}{20.6}{66}{.8}{sea}
\PLdot{36}{21}{sea}{5}\PLdot{58}{31}{sea}{5}\PLdot{58}{21}{sea}{5}\PLdot{58}{11}{sea}{5}
\PLdot{80}{21}{sea}{5}\PLdot{102}{21}{sea}{5}\PLdot{80}{71}{hot}{5}
\put(80,71){\circle{8}}
\end{picture}
\end{minipage}\hfill
\begin{minipage}{.46\linewidth}\raggedright
For \(k=7\), start at \(5\), so \(i=12\). The seven
offsets in Section~2 read the columns
\(5,11,12,13,14,19,26\). Adding \(k+2\) crosses into
row \(2\), column \(0\), at the ringed point \(14\).
\end{minipage}
\figtitle{fig:window}{The seven positions for \eqref{eq:checks}. Each strip represents one row \(j\)
of the pattern. The first four rows (shaded) supply the alternating prefix.}
\end{minipage}

Figure~\ref{fig:window} illustrates the boundary case \(r=k-2\).
The replacement preserves the three indicated boundary positions
and the parity of the column. For offsets \(0,k,2k,3k\), the
column is unchanged and the row increases by \(0,1,2,3\),
respectively. All row indices in this calculation are reduced
modulo \(9\). The offset \(k-1\) gives row \(j\), column \(k-1\)
if \(r=0\), and row \(j+1\), column \(r-1\) otherwise.
For \(d=1,2\), the offset \(k+d\) gives row \(j+1\), column \(r+d\)
if \(r+d<k\), and row \(j+2\), column \(r+d-k\) otherwise.
The same row decisions hold in the seven-column pattern.
The column parities agree after the shifts, including a crossing
to the next row since both \(k\) and \(7\) are odd.

Thus the \(63\) cyclic starts at \(k=7\) suffice. Substitution from
Table~\ref{tab:nine} verifies all three inequalities at each start.
Lean checks these by kernel reduction and proves the reduction for
every odd \(k\ge3\). Insertion now gives every odd \(n\ge9k\), proving
Theorem~\ref{thm:range}.

\section{The three fixed inner steps}

Tables~\ref{tab:low} and~\ref{tab:seven} in the appendix list \(9\), \(13\), and \(17\)
words at the odd orders \(7\) through \(23\), \(11\) through \(35\),
and \(15\) through \(47\) for \(k=3,5,7\), respectively.
A SAT search found these words using variables for the vertex labels
and induced gap colours. At the largest order for each step, the
search fixed the first \(3k+2\) columns to \(\alpha\).
Lean checks all \(39\) words and the three required prefixes.
The finite lists cover the admissible odd orders up to \(23,35,47\).
Inserting at these three orders covers all larger odd orders at the
corresponding steps and completes Theorem~\ref{thm:small}.

\section*{Related work}

Sundarrajan and Murugan already cover non-bipartite \(P(n,k)\) with
\(5\mid n\) and \(5\nmid k\), and they cover \(n=3k\) for
\(k\ge3\) \cite[Theorems~3.3 and~3.8]{sm}. The general
vertex-gap result for cycles in \cite{weffort} concerns the cycle
itself. The two theorems here concern the odd-order ranges stated
above. The later \href{https://github.com/troytsv/project-lemma/releases/tag/petersen-gap-conjecture-v1.0.1}{complete classification (Project Lemma 016, v1.0.1)}
proves Sundarrajan and Murugan's conjecture for every admissible
pair \((n,k)\). Historical priority for those ranges remains
undetermined.

\section*{Concluding remarks}
For the uniform family, only the seven entries in
Figure~\ref{fig:window} need to survive the change of width.
For the three fixed steps the short words bypass the nine-row
construction, with the same two-column insertion giving all larger
odd orders.

\section*{Appendix. Witnesses for steps three, five and seven}

Read the digits from index zero. A digit \(x\) gives the outer and inner labels
\((1+\lfloor x/3\rfloor,1+(x\bmod 3))\), respectively.
For instance \(6765887\) gives the rows \(3332333\) and \(1213332\).
Compute the two neighbour ranges at each index modulo \(n\), then compare
the ranges across the rim, spoke and inner edges.
In the last row for each \(k\), the first \(3k+2\) digits alternate \(1,4\).
These three words start the insertions.
\datatitle{tab:low}{Witnesses for \(k=3\) and \(k=5\), with repeatable words at \(23\) and \(35\).}

\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}[t]{rrl}
\(k\)&\(n\)&Word\\ \hline
3&7&\texttt{6765887}\\
3&9&\texttt{815238562}\\
3&11&\texttt{10036365610}\\
3&13&\texttt{0232101325001}\\
3&15&\texttt{010101010120202}\\
3&17&\texttt{01010101010120202}\\
3&19&\texttt{0101010101010120202}\\
3&21&\texttt{010101010101010120202}\\
3&23&\texttt{14141414141574687231875}\\
\end{tabular}\hfill
\begin{tabular}[t]{rrl}
\(k\)&\(n\)&Word\\ \hline
5&11&\texttt{65686585787}\\
5&13&\texttt{0320037452600}\\
5&15&\texttt{858387251528272}\\
5&17&\texttt{46114831476751351}\\
5&19&\texttt{4582736263726878715}\\
5&21&\texttt{316032013737505230230}\\
5&23&\texttt{10601062306152600101170}\\
5&25&\texttt{0101010101010101202020202}\\
5&27&\texttt{010101010101010101202020202}\\
5&29&\texttt{01010101010101010101202020202}\\
5&31&\texttt{0101010101010101010101202020202}\\
5&33&\texttt{010101010101010101010101202020202}\\
5&35&\texttt{14141414141414141345137263728271015}\\
\end{tabular}
\end{center}
\clearpage
\datatitle{tab:seven}{Witnesses for \(k=7\). The last word has the required prefix of length \(23\).}
\begin{center}
\small
\begin{tabular}{rrl}
\(k\)&\(n\)&Word\\ \hline
7&15&\texttt{232020230310101}\\
7&17&\texttt{06112120200700101}\\
7&19&\texttt{5828563281858567688}\\
7&21&\texttt{256065257030478236315}\\
7&23&\texttt{13363237445101758160633}\\
7&25&\texttt{5057414606331557314518474}\\
7&27&\texttt{232388858685858727323281815}\\
7&29&\texttt{65386252476584057515704133837}\\
7&31&\texttt{6012318560700101636202630300031}\\
7&33&\texttt{238562857885628468658277686151015}\\
7&35&\texttt{01010101010101010101012020202020202}\\
7&37&\texttt{0101010101010101010101012020202020202}\\
7&39&\texttt{010101010101010101010101012020202020202}\\
7&41&\texttt{01010101010101010101010101012020202020202}\\
7&43&\texttt{0101010101010101010101010101012020202020202}\\
7&45&\texttt{010101010101010101010101010101012020202020202}\\
7&47&\texttt{14141414141414141414141516114755002036265151575}\\
\end{tabular}
\end{center}

\section*{Verification}

Lean~4.36.0 checks both results on the finite simple graph,
including the neighbour-range rule, the upper bound and the odd-cycle
lower bound. Label values \(0,1,2\) in the finite Lean words
correspond to \(1,2,3\) above by adding one, which leaves every
gap unchanged. The solver generated candidate words, and the
finite checks in Lean verify them directly.
The \href{https://github.com/troytsv/project-lemma/tree/petersen-gap-labellings-v1.0.5/problems/008-petersen-gap-labellings}{tagged source} contains the formal declarations, contracts
and replay instructions. The script \texttt{check\_examples.py} reads
\texttt{solution/words.json} and tests the words and insertions.
\par\smallskip\noindent{\ttfamily\footnotesize
\def\tagaddress{https://github.com/troytsv/project-lemma/releases/tag/petersen-gap-labellings-v1.0.5}%
\href{\tagaddress}{\tagaddress}\par}

\paragraph{Contributions.} Troy Valiyaparampil directed the investigation. AI systems in OpenAI Codex helped select the problem, searched for labellings, developed the argument, wrote the Lean proofs and drafted the paper.

\PLreferences
\bibliographystyle{plain}
\bibliography{references}
\end{document}